\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareUnicodeCharacter{2115}{$\mathbb{N}$}
\DeclareUnicodeCharacter{2124}{$\mathbb{Z}$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{2211}{$\sum$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2227}{$\wedge$}
\DeclareUnicodeCharacter{2228}{$\vee$}
\DeclareUnicodeCharacter{2203}{$\exists$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2260}{$\neq$}
\DeclareUnicodeCharacter{27E8}{$\langle$}
\DeclareUnicodeCharacter{27E9}{$\rangle$}
\DeclareUnicodeCharacter{2223}{$\mid$}
\DeclareUnicodeCharacter{00AC}{$\neg$}
\newcommand{\LeaperAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}
\newcommand{\MuDivCommit}{\texttt{b71565e}}

\begin{document}

\title{Beluhov's Conjecture 1 on the least
non-multiple size of a Hamiltonian projection graph}

\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{Version 3, 19 December 2026}

\maketitle

\begin{abstract}
Beluhov's Conjecture 1 \cite{beluhov} (Section 10) concerns
$\mu_{\mathrm{Div}}(a,b)$, the least positive integer $n$ not
divisible by $a+b$ for which the projection graph $\Pi(a,b,n)$ is
Hamiltonian, for coprime $0<a<b<2a$. Write $d=b-a$ and
$\alpha=\lfloor b/d\rfloor$, $S=a+b$. We prove the conjecture for
all such pairs. For $d=1$ and $a\ge2$ we prove
$\mu_{\mathrm{Div}}(a,a+1)=a(2a+1)+1=(\alpha-1)S+1$; the case
$a=1$ is Lemma 4 of \cite{beluhov}, giving
$\mu_{\mathrm{Div}}(1,2)=4$. For $d\ge2$ we prove
$\alpha S<\mu_{\mathrm{Div}}(a,b)\le\alpha S+d$. The lower bounds
come from weight certificates with no fractional $2$-factor. The
upper bounds come from explicit Hamiltonian cycles. The
$d=1$ result, the $d\ge2$ lower bound, and the general
$d\ge2$ upper bound are formalized in Lean~4 and checked by
the Lean kernel. Section 6 records computational checks in a
non-proof role.
\end{abstract}

\section{Introduction}

We follow the definitions in \cite{beluhov}. Fix integers
$0<p<q$. The $(p,q)$-leaper moves from a cell $(x,y)$ to a cell
$(x',y')$ exactly when $\{|x-x'|,|y-y'|\}=\{p,q\}$. A tour of the
leaper on a board is a closed sequence of leaper moves visiting
every cell exactly once and returning to the start, with at least
three moves. In graph terms a tour is a Hamiltonian cycle of the
leaper graph. A pseudotour is a spanning $2$-regular subgraph,
equivalently a $2$-factor or cycle cover, not necessarily
connected. A fractional $2$-factor assigns to each edge a weight
in $[0,1]$ so that the incident weights at every vertex sum to $2$.

For an integer interval $I$ the projection graph $\Pi(p,q,I)$
has vertex set $I$, and $u$ and $v$ are adjacent exactly when
$|u-v|\in\{p,q\}$. When only the size $n=|I|$ matters we write
$\Pi(p,q,n)$ and take $I=[0,n-1]$.

In Section 10 of \cite{beluhov} the parameters are renamed
$(a,b)$ with $0<a<b$ and $\gcd(a,b)=1$. Two facts there are used
below. Lemma 1 (Section 3) says that $\Pi(a,b,a+b)$ is a single
cycle, and Lemma 2 (Section 3) says that $\Pi(a,b,k(a+b))$ is
Hamiltonian for every $k\ge1$, by stitching copies of Lemma 1.
Section 10 of \cite{beluhov} notes that $a+b$ is the smallest
Hamiltonian size. Hence every multiple of $S=a+b$ is Hamiltonian,
and the question is what happens at the intervening sizes.
Beluhov defines $\mu_{\mathrm{Div}}$ as the smallest positive
integer such that $a+b$ does not divide $\mu_{\mathrm{Div}}$ and
yet $\Pi(a,b,\mu_{\mathrm{Div}})$ is Hamiltonian. By Lemma 4
there (Section 3), if $a=1$ and $b=2$ then
$\mu_{\mathrm{Div}}(1,2)=4$. No further claim about
$\Pi(1,2,n)$ for other $n$, and no uniqueness claim for a tour
at $n=4$, is needed below. In particular, $n=1,2$ admit no tour,
$n=3$ has the tour with edges $0$--$1$, $1$--$2$, $2$--$0$ by
Lemma~4, and $n=3$ is excluded from $\mu_{\mathrm{Div}}$ only
because $S=3$ divides $3$.

Beluhov states Conjecture 1 in Section 10 of \cite{beluhov}
as follows. Suppose $2a>b$, let $d=b-a$ and
$\alpha=\lfloor b/d\rfloor$. Then
$\alpha(a+b)<\mu_{\mathrm{Div}}\le\alpha(a+b)+d$ when $d\ge2$,
and $\mu_{\mathrm{Div}}=(\alpha-1)(a+b)+1$ when $d=1$. The
author reports verifying Conjecture 1 for all 107 pairs with
$d\le7$ and $\alpha\le7$. The pairs in that verification are the
coprime pairs $0<a<b<2a$ with $d\le7$ and $\alpha\le7$.

For contrast, Proposition 1 of \cite{beluhov} (Section 10)
treats the range $2a<b$: there
$\mu_{\mathrm{Div}}=3a+b$, with $a+b<\mu_{\mathrm{Div}}<2(a+b)$.
This note does not reprove Proposition 1.

\begin{theorem}\label{thm-main}
Let $0<a<b<2a$ with $\gcd(a,b)=1$. Write $d=b-a$,
$S=a+b$, and $\alpha=\lfloor b/d\rfloor$. Then:
\begin{enumerate}
\item[(i)] if $d=1$ and $a\ge2$, then
$\mu_{\mathrm{Div}}(a,a+1)=a(2a+1)+1=(\alpha-1)S+1$;
\item[(ii)] $\mu_{\mathrm{Div}}(1,2)=4$, as in Lemma 4 of
\cite{beluhov};
\item[(iii)] if $d\ge2$, then
$\alpha S<\mu_{\mathrm{Div}}(a,b)\le\alpha S+d$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm-main} proves Conjecture 1 for every admissible
pair, that is, every coprime pair with $0<a<b<2a$. Sections 3
and 4 prove the lower and upper bounds. Section 5 records the
Lean formalization status. Section 6 records computational
checks; they are not part of the proof. The definitions used
are: $\mu_{\mathrm{Div}}(a,b)$ is the least positive integer
$n$ with $S\nmid n$ and $\Pi(a,b,n)$ Hamiltonian, and is
$\infty$ if no such $n$ exists. The theorem shows the value is
finite in every case stated. Version 2 revises notation and
exposition following a review of version 1, with no mathematical
changes. Version 3 corrects the typesetting of the title, with no
other changes.

\section{Notation and coordinates}

Fix $0<a<b<2a$ with $\gcd(a,b)=1$ unless a section says
otherwise. Write $d=b-a$, $S=a+b$, and
$\alpha=\lfloor b/d\rfloor$. Vertices are $0,\ldots,n-1$; an
$a$-edge joins $v$ and $v+a$, and a $b$-edge joins $v$ and $v+b$.
A spanning $2$-factor is a pseudotour. A tour is a Hamiltonian
cycle, identified with its edge set.

Two coordinate systems are used. In the lower bound for $d=1$
and in the general lower bound, vertices are written
$v=au+r$ with $0\le r<a$, that is, $u=v//a$ indexes blocks of
length $a$, where $x//y=\lfloor x/y\rfloor$ for $y>0$. In the upper bound for $d\ge2$ we use the position
(pos) coordinates of Section 4.2: with $u\equiv a^{-1}\pmod S$,
the vertex $(r,t)$, $0\le r<\alpha$, $0\le t<S$, has value
$v(r,t)=rS+\mathrm{off}(t)$, where $\mathrm{off}(t)=ta\bmod S$.
The $d$ remaining vertices are $p_j=\alpha S+j$, $0\le j<d$.

In the $d=1$ upper bound the coordinates $v=au+r$ are used with
edges of three kinds: $H$: $(u,r)$--$(u+1,r)$, value difference
$a$; $D$: $(u,r)$--$(u+1,r+1)$, value difference $a+1$; and
$W$: $(u,a-1)$--$(u+2,0)$, value difference $a+1$. Every step of
the $d=1$ construction is one of $H$, $D$, $W$ or a reverse of
one of them (for example the $H$ reverse $(u+1,r)$--$(u,r)$).

\section{Lower bounds: weight certificates}

The lower bound excludes a fractional $2$-factor, hence a
$2$-factor and a tour, at every size below the claimed value
that is not a multiple of $S$. Multiples of $S$ are Hamiltonian
by Lemma 2 of \cite{beluhov} and are excluded from the
definition of $\mu_{\mathrm{Div}}$.

\begin{lemma}[Certificate]\label{lem-cert}
Let $\pi:V\to\mathbb{Z}$ satisfy
$2\sum_v\pi_v>\sum_{uv\in E}\max(0,\pi_u+\pi_v)$. Then the graph
has no fractional $2$-factor, hence no $2$-factor and no tour.
\end{lemma}

\begin{proof}
Let $x:E\to[0,1]$ satisfy $\sum_{uv\ni v}x_{uv}=2$ at every
vertex. Then
$2\sum_v\pi_v=\sum_{uv\in E}(\pi_u+\pi_v)x_{uv}
\le\sum_{uv\in E}\max(0,\pi_u+\pi_v)x_{uv}
\le\sum_{uv\in E}\max(0,\pi_u+\pi_v)$, using $x\ge0$ and $x\le1$.
The strict inequality contradicts this chain.
\end{proof}

All certificates below take values in $\{+1,-1\}$. Then
$\max(0,\pi_u+\pi_v)$ is $2$ when both ends are $+1$ and $0$
otherwise. Let $N_{++}$ be the number of edges with both ends
$+1$, and put $g=\sum_v\pi_v-N_{++}$. The gap in
Lemma~\ref{lem-cert} is $2g$, so $g>0$ suffices. Write
$X_+=\{v:\pi_v=+1\}$ and $X_-=\{v:\pi_v=-1\}$. The $++$ edges are
exactly the edges inside $X_+$. Since $X_+$ and $X_-$ are disjoint and
$X_+\cup X_-=V$, we have $V\setminus X_-=X_+$. A directed edge from a
point of $X_+$ to a point of $V\setminus X_-=X_+$ is therefore an end
of a $++$ edge, so each $++$ edge gives two such directed edges
and every other edge gives none. Hence there are $2N_{++}$
directed edges from $X_+$ to $V\setminus X_-$. The directed edges
occur only in this count; the $X$ edges below are a different notion.

\subsection{Block counts}

For block length $L$ let $\theta_L(v)=(-1)^{v//L}$. If
$N=TL+R$ with $0\le R<L$ then
\begin{equation}\label{eq-block}
\sum_{v<N}\theta_L(v)=L[T\text{ odd}]+R(-1)^T,
\end{equation}
because full blocks cancel in pairs. We use $A(v)=\theta_a(v)$,
$B(v)=\theta_b(v)$, and the reflections
$A^r(v)=A(n-1-v)$, $B^r(v)=B(n-1-v)$. Reflection preserves
differences and $++$ counts, so $B^r$ has the same sums and
$++$ counts as $B$ on $[0,n)$, and likewise for $A$.

For $A$ on $[0,N)$: an $a$-edge joins consecutive blocks, so its
ends have opposite signs. A $b$-edge from $v=au+r$ lands in
block $u+1$ when $r<a-d$ and in block $u+2$ when $r\ge a-d$
(here $b=a+d$). Hence an $A$ $b$-edge is $++$ exactly when
$r\in[a-d,a)$, $u$ is even, and $v+b<N$.

For $B$ on $[0,N)$: a $b$-edge joins consecutive blocks, so its
ends have opposite signs. Write $v=bj+r$ with $0\le r<b$. An
$a$-edge stays in the same block exactly when $r<d$ (since
$b=a+d$), so it is $++$ exactly when $r<d$, $j$ is even, and
$v+a<N$; the counts used below are in Sections 3.2 and 3.3.

Edges are split by their lower endpoint relative to a cut $K$:
$LL$ edges have both ends $<K$, $RR$ edges have lower end
$\ge K$, and $X$ edges cross the cut. An $a$-edge crosses
exactly when its lower end lies in $[K-a,K)$; a $b$-edge crosses
exactly when its lower end lies in $[K-b,K)$.

\subsection{\texorpdfstring{The case $d=1$: a spliced certificate}{The case d=1: a spliced certificate}}

Fix $a\ge2$, $b=a+1$, $s=2a+1$. Write $n=ms+t$ with
$0\le t<s$. The sizes with $1\le n\le as$ and $s\nmid n$ are
exactly $0\le m\le a-1$ and $1\le t\le2a$. Put
$K=ms-at+1$ and
\[
\pi(v)=\begin{cases}A(v),&v<K,\\ B^r(v),&v\ge K,\end{cases}
\]
with $\pi=B^r$ throughout when $K\le0$. The right segment
length is $N:=n-K=(a+1)t-1$, which satisfies $N\ge a\ge2$ for
$t\ge1$, so $K\le n-1$ when $K\ge1$.

The pure $B$ half-gap is as follows. Put $Q=n//(a+1)$ and
$R=n\bmod(a+1)$, and let $C_B=\#\{j\text{ even}:(a+1)j+a<n\}$.
Writing $n-a-1=(a+1)(Q-1)$ when $R=0$ and
$(a+1)(Q-1)+R$ when $R>0$ (with $1\le R\le a$ in the second
case), the quotient in both cases is $Q-1$, and counting the
even $j$ gives $C_B=\lceil Q/2\rceil$. When $Q=0$ the quotient
is $-1$, the set is empty, and $C_B=\lceil Q/2\rceil=0$ still
holds. Hence by \eqref{eq-block},
\begin{equation}\label{eq-star}
g_B=(a+1)[Q\text{ odd}]+R(-1)^Q-\lceil Q/2\rceil,
\end{equation}
so $g_B=R-p$ when $Q=2p$ and $g_B=a-p-R$ when $Q=2p+1$.

Write $n=ms+t=2m(a+1)+(t-m)$ and $t-m=(a+1)u+R$ with
$0\le R<a+1$. Since $t-m\in[2-a,2a]$, we have
$u\in\{-1,0,1\}$ and $Q=2m+u$.

If $K\le0$ then $\pi=B^r$ and $g=g_B$. When $u=0$,
$K\le0$ means $(2a+1)m+1\le at$; if $2m\ge t$ then
$at\le2am<(2a+1)m+1$, a contradiction, so $t>2m$ and
$g_B=t-2m\ge1$. When $u=1$, $g_B=a-m-R=s-t\ge1$ since
$t\le2a$. When $u=-1$, that is $t<m$, $K\le0$ would force
$t>2m\ge m$, contradicting $t<m$; this branch is empty. So
$g\ge1$ when $K\le0$.

Suppose $K\ge1$. Write $q_A=K//a$ and $r_A=K\bmod a$. From
$K=a(2m-t)+(m+1)$ we get: if $m\le a-2$ (branch B) then
$q_A=2m-t$ and $r_A=m+1$ (and $K\ge1$ forces $t\le2m$); if
$m=a-1$ (branch A) then $K=a(2a-1-t)$, so $r_A=0$ and
$q_A=2a-1-t$ (and $K\ge1$ forces $t\le2a-2$). The segment sums, that is,
$S_A(K)=\sum_{v<K}A(v)$ and $S_B(N)=\sum_{v<N}B(v)$ (the second
equals the right segment sum, by reflection), are
$S_A(K)=a[q_A\text{ odd}]+r_A(-1)^{q_A}$ by
\eqref{eq-block}, and $S_B(N)=a$ when $t$ is odd and $1$ when
$t$ is even, because $N=(a+1)(t-1)+a$.

The six $++$ classes are: $c_a^{LL}=0$, since left $a$-edges
have opposite signs; $c_{a+1}^{LL}=\#\{j\ge0:a(2j+2)<K\}$,
since left $b$-edges are $++$ only for $W$ edges with even
lower block; $c_{a+1}^{RR}=0$, by reflection to the pure $B$
$b$-edges; and $c_a^{RR}=\lfloor t/2\rfloor$, since right
$a$-edges correspond under reflection to $B$ $a$-edges of
length $N=(a+1)(t-1)+a$, whose $++$ starts are
$(a+1)j$ with $j$ even and $j\le t-2$. For the crossing
$a$-edges, the upper end reflects into $[N-a,N)$, which lies
in block $t-1$ of $B$; so $c_a^X=0$ when $t$ is even, and when
$t$ is odd it is the number of $+1$ values of $A$ on
$[K-a,K)$. For the crossing $b$-edges, all reflected upper
ends lie in block $t-1$ of $B$ except the start $v=K-1$, which
lies in block $t-2$ (and the edge is absent when $t=1$); hence
with $\mathrm{cnt}_b$ the number of $+1$ values of $A$ on
$[K-a-1,K)$ and $\mathrm{last}_A=[A(K-1)=+1]$,
$c_{a+1}^X=\mathrm{cnt}_b-\mathrm{last}_A$ when $t$ is odd and
$\mathrm{last}_A$ when $t$ is even. The counts
$\mathrm{cnt}_a$ on $[K-a,K)$ and $\mathrm{cnt}_b$ are read
from the block containing the interval: $[K-a,K)$ has $r_A$
points in block $q_A$ and $a-r_A$ in block $q_A-1$, giving
$\mathrm{cnt}_a=r_A$ if $q_A$ is even and $a-r_A$ if $q_A$ is
odd (the formula also holds when $K<a$, where the interval
truncates to $[0,K)$). When $r_A>0$, $[K-a-1,K)$ has $r_A$
points in block $q_A$ and $a+1-r_A$ in block $q_A-1$; when
$r_A=0$ it has one point in block $q_A-2$ and $a$ points in
block $q_A-1$. Also $c_{a+1}^{LL}$ equals $\lfloor q_A/2\rfloor$
when $r_A>0$ and $\lfloor(q_A-1)/2\rfloor$ when $r_A=0$, from
$a(2j+2)<aq_A+r_A$.

Substituting the $(m,t)$ forms of $q_A,r_A$ gives $g=1$ in all
four cases. Branch B, $t$ even ($t=2u$): $q_A$ even,
$r_A=m+1$, $S_A=m+1$, $S_B=1$, $c_a^{RR}=u$,
$c_{a+1}^{LL}=m-u$, $c_a^X=0$, $c_{a+1}^X=1$, so
$g=(m+1)+1-u-(m-u)-0-1=1$. Branch B, $t$ odd ($t=2u+1$):
$q_A$ odd, $S_A=a-m-1$, $S_B=a$, $c_a^{RR}=u$,
$c_{a+1}^{LL}=m-u-1$, $c_a^X=a-m-1$,
$c_{a+1}^X=a-m$, so
$g=(a-m-1)+a-u-(m-u-1)-(a-m-1)-(a-m)=1$.
Branch A, $t$ even: $q_A$ odd, $S_A=a$, $S_B=1$,
$c_a^{RR}=u$, $c_{a+1}^{LL}=a-1-u$, $c_a^X=0$, $c_{a+1}^X=1$, so $g=a+1-u-(a-1-u)-0-1=1$.
Branch A, $t$ odd ($t=2u+1$, $q_A=2a-2-2u$ even):
$K\ge1$ gives $q_A\ge1$, and $q_A$ even then gives
$q_A\ge2$ (equivalently $u\le a-2$); $S_A=0$, $S_B=a$,
$c_{a+1}^{LL}=\lfloor(q_A-1)/2\rfloor=a-2-u$,
$c_a^{RR}=u$, $c_a^X=0$, $c_{a+1}^X=1$, so $g=0+a-u-(a-2-u)-0-1=1$.

Thus $g\ge1$ for every $1\le n\le as$ with $s\nmid n$. By
Lemma~\ref{lem-cert} there is no tour at those sizes. Any
tour at a non-multiple $n<as+1$ would have $n\le as$, so
$\mu_{\mathrm{Div}}(a,a+1)\ge as+1=a(2a+1)+1$. For $d=1$,
$\alpha=\lfloor(a+1)/1\rfloor=a+1$ and
$(\alpha-1)S+1=a(2a+1)+1$, agreeing with the bound just proved.
Section 4.1 gives a tour at $n=as+1$, which
is not a multiple of $s$, so equality holds. This proves
Theorem~\ref{thm-main}(i) once the upper bound is in place.

\subsection{\texorpdfstring{The general case $d\ge2$: an aligned splice}{The general case d\string\ge2: an aligned splice}}

Fix coprime $a<b<2a$ with $d=b-a\ge2$, $S=a+b$,
$\alpha=\lfloor b/d\rfloor$. Write $n=mS+t$ with $0\le t<S$.
The sizes with $S\nmid n$ and $1\le n<\alpha S$ are exactly
$0\le m\le\alpha-1$ and $1\le t\le S-1$. Put
$j=\lfloor(t-1)/d\rfloor$, $u=(t-1)-jd\in[0,d)$,
$Q=\max(0,2m-j)$, $K=aQ$, and
\[
\pi(v)=\begin{cases}A(v),&v<K,\\ B^r(v),&v\ge K.\end{cases}
\]
The splice point is aligned to an $a$-block boundary. Let
$E(x)=\lfloor x/2\rfloor+1$ for $x\ge0$ and $E(x)=0$ for $x<0$,
the number of even integers in $[0,x]$.

Two facts about the parameters are used. First, $md<a$: from
$m\le\alpha-1$ we get $md\le(\alpha-1)d\le b-d=a$, and $md=a$
would give $d\mid a$ and $\alpha d=b$, hence $d\mid b$, so
$d\mid\gcd(a,b)=1$, contradicting $d\ge2$. Second, write
$N=n-K$ and $N=Tb+r_B$ with $0\le r_B<b$. In the uncapped
regime $Q>0$ one has $m\ge1$, $j=2m-Q$,
$N=mS+t-a(2m-j)=jb+R$ where $R=md+u+1$, and $R<b$: indeed
$R\le md+d=(m+1)d\le\alpha d\le b$, and $R=b$ would force
$md\ge a$, excluded above. So $T=j$ and $r_B=R$. In the capped
regime $Q=0$ one has $\lfloor(t-1)/d\rfloor\ge2m$; writing
$t-1=(2m+k)d+u$ gives $n=2mb+V$ with $V=(m+k)d+u+1=t-md$ and
$W:=V//b\in\{0,1\}$, since $0\le V=t-md\le S-1<2b$.

The six classes at the aligned cut are as follows. The left
segment sum is $a[Q\text{ odd}]$ (no remainder, since $K=aQ$),
and the right segment sum is $b[T\text{ odd}]+r_B(-1)^T$.
$c_a^{LL}=0$ and $c_b^{RR}=0$ as before.
$c_b^{LL}=d\,E(Q-3)$: a left $b$-edge is $++$ exactly when its
lower block $u'$ is even, its row lies in $[a-d,a)$ ($d$ choices),
and $u'+2<Q$, which gives $E(Q-3)$ even values of $u'$.
$c_a^{RR}=d\,E(T-1)+[T\text{ even}]\,(r_B-a)_+$, where
$x_+=\max(0,x)$: under reflection a right $a$-edge is $++$
exactly when its reflected start lies in an even $b$-block and
stays in that block after adding $a$; full even blocks
$j<T$ contribute $d$ starts each, and the last block
contributes $(r_B-a)_+$ when $T$ is even.
For $c_a^X$ the lower ends lie in $[K-a,K)$, where $A$ is
constant $(-1)^{Q-1}$, and the reflected upper
ends lie in $[N-a,N)$. If $r_B\ge a$ this interval lies in
block $T$, so $c_a^X$ is $a$ when $Q$ is odd and $T$ even, and
$0$ otherwise. If $r_B<a$ the interval meets blocks $T-1$
(length $a-r_B$) and $T$ (length $r_B$); when $Q$ is even
$A=-1$ on the lower ends so $c_a^X=0$, and when $Q$ is odd
$c_a^X$ is $a-r_B$ if $T$ is odd and $r_B$ if $T$ even.
For $c_b^X$ write $\mathrm{cnt}_1$ and $\mathrm{cnt}_2$ for the
numbers of $+1$ values of $A$ on $[K-b,K-b+r_B)$ and
$[K-b+r_B,K)$. The reflected upper ends lie in block $T$ for
the first $r_B$ starts and in block $T-1$ for the rest, so
$c_b^X=\mathrm{cnt}_1$ when $T$ is even and $\mathrm{cnt}_2$
when $T$ is odd. The interval $[K-b,K)$ consists of $d$
points in block $Q-2$ and $a$ points in block $Q-1$; hence
when $Q$ is even, $\mathrm{cnt}_1=\min(r_B,d)$ and
$\mathrm{cnt}_2=d-\mathrm{cnt}_1$; when $Q$ is odd,
$\mathrm{cnt}_1=\max(0,r_B-d)$ and $\mathrm{cnt}_2=a-\mathrm{cnt}_1$.
When $Q=0$ both crossing classes are empty. Altogether,
\begin{equation}\label{eq-gen}
g=a[Q\text{ odd}]+b[T\text{ odd}]+r_B(-1)^T-dE(T-1)
-[T\text{ even}](r_B-a)_+-c_a^X-dE(Q-3)-c_b^X.
\end{equation}

In the uncapped regime $Q=2m-j$ has the same parity as $j$,
$T=j$, $r_B=R$ with $d<R<b$. If $j=2p$ is even then $Q$ is
even, $c_a^X=0$, $c_b^X=\min(R,d)=d$, and the identities
$p+E(Q-3)=m-1$ hold. When $R\le a$,
$g=R-d(m-1)-d=R-md=u+1\ge1$; when $R>a$,
$g=R-(R-a)-d(m-1)-d=a-md\ge1$. If $j=2p+1$ is odd then $Q$ is
odd, $c_a^{RR}=d(p+1)$, $c_a^X$ is $a-R$ when $R\le a$ and $0$
otherwise, $c_b^X=a-(R-d)$, and $(p+1)+E(Q-3)=m$. When
$R\le a$, \eqref{eq-gen} reads
$g=a+(b-R)-d(p+1)-(a-R)-dE(Q-3)-(a-R+d)
=d+R-d-d((p+1)+E(Q-3))=R-md=u+1\ge1$,
where the second equality merges $b-a=d$; when $R>a$ it
reads $g=a+(b-R)-d(p+1)-dE(Q-3)-(a-R+d)
=b-d-dm=a-md\ge1$ by the same merge.

In the capped regime $K=0$ and $\pi=B^r$. Then $n=2mb+V$ with
$W=V//b\in\{0,1\}$ and $(T,r_B)=(2m+W,V-Wb)$. When $W=0$,
$g=V-dm-(V-a)_+$: if $V\le a$ this is $V-dm=kd+u+1\ge1$, and
if $V>a$ it is $a-dm\ge1$. When $W=1$,
$g=2b-V-dm-d=2b-t-d\ge1$, since $V=t-md$ and
$2b-(S-1)-d=b-a+1-d=1$ with $t\le S-1$.

Hence $g\ge1$ for every non-multiple $n<\alpha S$. By
Lemma~\ref{lem-cert} there is no tour there, so
$\mu_{\mathrm{Div}}(a,b)>\alpha S$. This is the lower bound in
Theorem~\ref{thm-main}(iii).

\section{Upper bounds: explicit tours}

\subsection{\texorpdfstring{The case $d=1$}{The case d=1}}

Fix $a\ge2$, $s=2a+1$, $n=as+1$. Vertices are $(u,r)$ with
$0\le u\le2a$, $0\le r<a$, plus the single vertex $(2a+1,0)$ of
value $a(2a+1)$. Put $Q_0=\lfloor a/2\rfloor$,
$c_m=4m+2$, $t_m=2m+1$ for $0\le m<Q_0$. The tour is the
concatenation
\[
\mathrm{Head}\;A_0\cdots A_{Q_0-1}\;\mathrm{Corner}\;
D_{Q_0-1}\cdots D_0,
\]
where the segments (endpoints included, each vertex listed
once) are:
\begin{itemize}
\item Head: $(0,0)$, then $(1,r),(0,r)$ for $r=1,\ldots,a-1$.
\item $A_m$ ($c=c_m$, $t=t_m$): $(c,0),(c+1,0)$; then
$(c+2,r),(c+1,r)$ for $r=1,\ldots,t$; then, if $t+1\le a-1$,
the single $(c+2,t+1)$ and $(c+3,r),(c+2,r)$ for
$r=t+2,\ldots,a-1$. If $t=a-1$ the last part is empty.
\item Corner, $a$ odd: $(2a,0),(2a+1,0)$, then
$(2a-1,a-1),(2a,a-1),\ldots,(2a-1,1),(2a,1)$, then
$(2a-1,0),(2a-2,0)$. Corner, $a$ even: $(2a+1,0),(2a,0)$.
\item $D_m$ ($c=c_m$, $t=t_m$): $(c,r),(c+1,r)$ for
$r=a-1$ down to $t+1$ (empty if $t=a-1$); the single $(c,t)$;
then if $m\ge1$, $(c-1,r),(c,r)$ for $r=t-1$ down to $1$ and
$(c-1,0),(c-2,0)$; if $m=0$, instead $(1,0)$.
\end{itemize}

Every consecutive pair differs by $a$ or $a+1$. Inside Head:
$(0,0)\to(1,1)$ is a $D$ step, $(1,r)\to(0,r)$ is an $H$
reverse, and $(0,r)\to(1,r+1)$ is $D$. The junction
$(0,a-1)\to(2,0)$ is $W$. Inside $A_m$ the steps are $H$, $D$,
and $H$ reverses, including $(c+1,t)\to(c+2,t+1)$ and
$(c+2,t+1)\to(c+3,t+2)$. The junction $A_m\to A_{m+1}$ for
$m<Q_0-1$ is $W$ with $u=c_m+2$, since $t_m<a-1$ there. The
junction $A_{Q_0-1}\to\mathrm{Corner}$ is $W$ when $a$ is odd
($u=2a-2$) and a step of difference $a+1$ when $a$ is even
(values $2a^2-1$ and $2a^2+a$). Inside the odd Corner the steps
are $H$, $W$ reverse, $H$, and $D$ reverses in the descent; the
even Corner is a single $H$ reverse. The junction
$\mathrm{Corner}\to D_{Q_0-1}$ is a $W$ reverse in both
parities. Inside $D_m$: main pairs are $H$, junctions are $D$
reverses, $(c,t)\to(c-1,t-1)$ is a $D$ reverse (for $m=0$,
$(2,1)\to(1,0)$), tail pairs are $H$, and $(c-1,0)\to(c-2,0)$
is an $H$ reverse. The junction $D_m\to D_{m-1}$ is a $W$
reverse with $u=c_m-4$. The closing step $(1,0)\to(0,0)$ is an
$H$ reverse. All segment-internal steps and all junctions are
accounted for.

Every vertex occurs exactly once. Columns $0$ and $1$ are
covered by Head and $D_0$: column $0$ gets all rows from Head,
column $1$ gets rows $1,\ldots,a-1$ from Head and row $0$ from
$D_0$. In the four-column block $m$ (columns $c,c+1,c+2,c+3$), column $c$ gets
row $0$ from $A_m$, rows $1,\ldots,t-1$ from the $D_m$ tail
(empty for $m=0$), row $t$ from the $D_m$ single, and rows
$t+1,\ldots,a-1$ from the $D_m$ main pairs. Column $c+1$ gets
rows $0,\ldots,t$ from $A_m$ and rows $t+1,\ldots,a-1$ from
$D_m$ main (if $t=a-1$, $A_m$ alone gives all rows). Column
$c+2$ gets rows $1,\ldots,a-1$ from $A_m$ and row $0$ from the
exit vertex of $D_{m+1}$, or from the Corner last vertex when
$m=Q_0-1$. Column $c+3$ gets rows $t+2,\ldots,a-1$ from $A_m$
and rows $0,\ldots,t+1$ from the $D_{m+1}$ tail when
$m<Q_0-1$; when $m=Q_0-1$ and $a$ is odd, the Corner descent
gives column $2a-1$ entirely; when $m=Q_0-1$ and $a$ is even,
column $2a+1$ has only row $0$, given by the Corner. For odd
$a$, column $2a$ is given by the Corner and column $2a+1$ has
only $(2a+1,0)$. Empty ranges ($t=a-1$, $t=a-2$, $m=0$,
$Q_0=1$) are read as empty, and the remaining pieces still
give the full row set in each column. Hence the sequence is a
single Hamiltonian cycle of $\Pi(a,a+1,as+1)$. Since $as+1$ is
not divisible by $s$, $\mu_{\mathrm{Div}}(a,a+1)\le as+1$.
With the lower bound of Section 3.2,
$\mu_{\mathrm{Div}}(a,a+1)=a(2a+1)+1$.

\subsection{\texorpdfstring{The case $d\ge2$: sectors}{The case d\string\ge2: sectors}}

Fix coprime $a<b<2a$ with $d=b-a\ge2$. Write $a=qd+e$ with
$0\le e<d$; since $\gcd(a,d)=1$, we have $e\ne0$ and
$\gcd(e,d)=1$. Then $\alpha=q+1=\lfloor b/d\rfloor\ge2$ and
$S=a+b=(2q+1)d+2e$. The target size is $n^*=\alpha S+d$.

Overview. The construction puts the values $0,\ldots,\alpha S-1$
in the pos coordinates $(r,t)$, $0\le r<\alpha$, $0\le t<S$, so
that moving one step in $t$ adds $a$ modulo $S$. The $d$ extra
values $p_j=\alpha S+j$ sit outside the rectangle and each has
exactly two neighbours, on the top row. The $d$ defect columns,
where the offset lies in $[0,d)$, cut every row into $d$ sectors;
sector $k$ is short when $k+e<d$ and long when $k+e\ge d$. Each
sector row is cut at $c(k,r)$ into a left part $U_r(k)$ with
$s=1,\ldots,c(k,r)$ and a right part $D_r(k)$ with
$s=c(k,r)+1,\ldots,L-1$. The skeleton joins these parts by row
edges and by the cross-row edges below. After the virtual edges
at the $p_j$ are removed, the skeleton splits into $d$ forward
walks $A_j\to B_{j+e}$, where $A_j=(\alpha-1,j,1)$ and
$B_j=(\alpha-1,j-e,L-1)$. When $\alpha$ is odd, patch C changes
only the rows $1$ to $2$ in sectors $m\ne0$ and keeps the same
walk endpoints. Since $\gcd(e,d)=1$, the map $j\mapsto j+e$ is
one $d$-cycle, so the walks joined by the $p_j$ form one tour.

Use pos coordinates: with $u\equiv a^{-1}\pmod S$ the vertex
$(r,t)$, $0\le r<\alpha$, $0\le t<S$, has value
$v=rS+\mathrm{off}(t)$, $\mathrm{off}(t)=ta\bmod S$. The
remaining vertices are $p_j=\alpha S+j$, $0\le j<d$. Row edges
$(r,t)$--$(r,t+1)$ (cyclically in $t$) have value difference
$a$ up to sign, that is, difference $a$ or $S-a=b$. Cross-row
edges: $(r,t)$--$(r+1,t-1)$ exists exactly when
$\mathrm{off}(t)\ge a$ (difference $S-a=b$), and
$(r,t)$--$(r+1,t+1)$ exists exactly when
$\mathrm{off}(t)\ge b$ (difference $S-b=a$). Call a row edge
$(r,t)$--$(r,t+1)$ an $h$-edge (horizontal edge); in sector
coordinates it is $(r,k,s)$--$(r,k,s+1)$ for some sector $k$ and
position $s$. In the skeleton below, $E2$, $E2_0$ and $M$ use the
step $(r,t)$--$(r+1,t-1)$, of value difference $b$, with $s$
dropping by $1$; $E1$, $P_0$ and $P$ use the step
$(r,t)$--$(r+1,t+1)$, of value difference $a$, with $s$ rising by
$1$ (for $P$, the end point $(r,k-e,L-1)$ has $t$ one less than
the defect position of sector $k$).

\subsubsection{Sector coordinates, offsets, and cuts}

The defect columns are the $t$ with $\mathrm{off}(t)\in[0,d)$;
there are $d$ of them, indexed by $j$, with
$\mathrm{off}(ju)=j$. Along the pos circle the offsets grow by
$a$ at each step. Write a sector for the interval from one
defect column to the next. For a defect $j$ and $s\ge0$ put
$R_s=j+sa-S\lfloor(j+sa)/S\rfloor=\mathrm{off}(ju+s)$.
$\lfloor(j+sa)/S\rfloor=m$ holds exactly when the two-sided
bound $mS\le j+sa<(m+1)S$ holds, and then $R_s$ is the unique
number in $[0,S)$ congruent to $j+sa$ modulo $S$. We use
$a=qd+e$ with $0\le e<d$ and $S=(2q+1)d+2e$, so $S-2a=d$ and
$s=2k$ gives $j+2ka=(2kq)d+2ke+j$ while $s=2k+1$ gives
$j+(2k+1)a=(2kq+q)d+(2k+1)e+j$. The short case is $j+e<d$
and the long case is $j+e\ge d$. In each line below $R_s$ is
a candidate remainder: the displayed identity shows
$R_s\equiv j+sa\pmod S$, and the displayed inequalities show
$0\le R_s<S$, so $R_s$ is the true remainder and the stated
$m$ is the floor. This is the complete verification in each
line; no further floor check is needed.

At $s=1$ take $R=j+a$ and $m=0$. Then
$s=1$ gives $j+a$ itself, and $j\le d-1$ gives
$a\le R\le b-1<S$, so $\mathrm{off}=j+a\in[a,b)$ and
$\lfloor(j+a)/S\rfloor=0$.

At even $s=2k$, $1\le k\le q$, take
$R=j+2a-(k-1)d$ and $m=k-1$. The identity is
$j+2ka-(k-1)S=j+2a-(k-1)(S-2a)=j+2a-(k-1)d=R$.
For the bounds, $R-b=j+a-kd\ge j+e\ge1$, using
$a-kd\ge a-qd=e$ for $k\le q$, so $R>b$; and
$R\le2a+d-1=S-1<S$, using $j\le d-1$ and $-(k-1)d\le0$ for
$k\ge1$. Hence $0\le R<S$, $\lfloor(j+2ka)/S\rfloor=k-1$,
and $\mathrm{off}=R\ge b$; in fact $R\ge b+1$ since
$R-b\ge1$ above.

At odd $s=2k+1$, $1\le k\le q$, take
$R=j+a-kd=j+e+(q-k)d$ and $m=k$. The identity is
$j+(2k+1)a-kS=j+a-k(S-2a)=j+a-kd=R$.
For $k\ge1$, $R-a=j-kd\le(d-1)-d<0$, so $R<a$. The lower
bound splits. If $1\le k\le q-1$ then
$R-d=j+e+(q-k-1)d\ge e\ge1$, so $\mathrm{off}\in[d,a)$.
If $k=q$ and the long case holds ($j+e\ge d$) then
$R=j+e\in[d,a)$, since $j+e\le d-1+e<d+e\le a$ for $q\ge1$,
so this is an interior point. If $k=q$ and the short case
holds ($j+e<d$) then $R=j+e\in[0,d)$, the successor
defect. In all three subcases $0\le R<S$ (as $R<a<S$),
so $\lfloor(j+(2k+1)a)/S\rfloor=k$ and the offset component
is this $R$; the landing set is read off from the split.

In the long case at $s=2q+2$, take $R=j+a+e$ and $m=q$.
Indeed $j+2(q+1)a-qS=j+2a-qd$, and $2a-qd=a+e$ because
$2a-qd=2(qd+e)-qd=qd+2e=a+e$. Also $R-b=j+e-d\ge0$ by the
long condition, with equality $R=b$ allowed when $j+e=d$,
and $S-R\ge a+d-e-d+1=a-e+1>0$ since $a>e$ for $q\ge1$,
so $b\le R<S$ and $\mathrm{off}=j+a+e\ge b$. Note
$j+a+e\ne b$ in general: they differ by $d-e\ne0$ when
$j+e>d$; the value $j+a+e$ is not to be confused with $b$.

In the long case at $s=2q+3$, take $R=j+e-d$ and $m=q+1$.
Substituting $a=qd+e$ and $S=(2q+1)d+2e$ gives
$(2q+3)a-(q+1)S=e-d$, hence
$j+(2q+3)a-(q+1)S=j+e-d=R$, and $0\le R<d<S$ by the long
condition, so $\lfloor\cdot\rfloor=q+1$ and the offset is
the successor defect $j+e-d$.

Collecting the lines, every $0<s<L$ has $\mathrm{off}\ge d$:
$s=1$ gives $\mathrm{off}=j+a\ge a\ge d$; even $s=2k$,
$1\le k\le q$, gives $\mathrm{off}\ge b+1>d$; the long
$s=2q+2$ gives $\mathrm{off}\ge b>d$; odd interior
$s\ge3$, $s\le L-2$ (including the long $s=2q+1=L-2$),
gives $\mathrm{off}\in[d,a)$. A further defect needs
$sa\equiv\mathrm{off}'-j\pmod S$ for some
$\mathrm{off}'\in[0,d)$; the table excludes $0<s<L$, and
$s=L$ gives the unique hit $\mathrm{off}=j+e$ (short) or
$j+e-d$ (long), i.e.\ $j\to(j+e)\bmod d$. Hence the sector
after $j$ has distance $L=2q+1$ when $j+e<d$ (short sector,
$L_S=2q+1=2\alpha-1$, $d-e$ of them) and $L=2q+3$ when
$j+e\ge d$ (long sector, $L_L=2q+3=2\alpha+1$, $e$ of them).
Sector $k$ means the sector with left defect $k$; its
successor is $k+e$ and its predecessor is $k-e$ modulo $d$.

In sector terms the cross-row edges are: the $s=1$ point
connects to $(r+1,0)$ of the same sector; even interior points
$s=2k$ connect to $(r+1,s-1)$ and $(r+1,s+1)$; odd interior
points $s\ge3$ and defect points have no upward edge. This
follows from the offsets above: $s=1$ has
$\mathrm{off}=j+a\ge a$; even interior points have
$\mathrm{off}\ge b$; odd $s\ge3$ interior points have
$\mathrm{off}\in[d,a)$; defects have $\mathrm{off}<d\le a$.
Row $0$ has no downward edges.

Each $p_j$ has exactly two neighbours: the top-row points with
offsets $a+j$ and $b+j$, subtracted by $a$ and $b$ respectively
(adding $a$ or $b$ goes out of range). In sector terms these
are the $s=1$ point of sector $j$ and the $s=L-1$ point of the
predecessor sector $j-e$, with value differences $b$ and $a$.
Write $A_j=(\alpha-1,j,1)$ and $B_j=(\alpha-1,j-e,L-1)$ for
these two neighbours of $p_j$; thus $(\alpha-1,k,L-1)=B_{k+e}$.

Cut each sector row at $c(k,r)$: for short sectors ($k+e<d$)
$c(k,r)=2r-1$ ($r\ge1$), for long sectors ($k+e\ge d$)
$c(k,r)=2r+1$, and $c(k,0)=1$ for both types. For
$r\le\alpha-1$ one has $c(k,r)\le L-2$, so
the $U$ segment $s=1,\ldots,c$ and the $D$ segment
$s=c+1,\ldots,L-1$ are both nonempty, and $c+2\le L$. On the
top row $r=\alpha-1$, $c=L-2$ and $D=\{L-1\}$ is a single
point.

\subsubsection{The skeleton and patch C}

The skeleton edge set is:
\begin{enumerate}
\item Row edges. Row $0$: in each sector take $h$ edges
$s=0$ (defect to $s=1$) and $s=2,\ldots,L-1$; the cut is at
$s=1$. Row $r\ge1$: take $s=1,\ldots,c-1$ and
$s=c+1,\ldots,L-1$; the cut is at $s=c$, and the $s=0$ edge is
not taken.
\item Vertical edges, $1\le r<\alpha-1$: $E2$:
$(r,k,1)$--$(r+1,k,0)$, and $E1$:
$(r,k,c+1)$--$(r+1,k,c+2)$, where $c=c(k,r)$; note
$c(k,r+1)=c(k,r)+2$, so $E1$ joins the first point of $D_r$
to the last point of $U_{r+1}$.
\item Row $0$ to row $1$: $E2_0$: $(0,k,1)$--$(1,k,0)$ for
both types; for short sectors the $M$ edge
$(0,k,2)$--$(1,k,1)$, and for long sectors the $P_0$ edge
$(0,k,2)$--$(1,k,3)$.
\item Virtual edges: for each $j$, the two edges of $p_j$
described above. Each $p_j$ has degree $2$ in the skeleton.
\end{enumerate}

When $\alpha$ is odd, patch C is applied once per sector
$m\ne0$: delete $E2$ $(1,m,1)$--$(2,m,0)$ and the row-$1$
predecessor edge $(1,m-e,L-1)$--$(1,m,0)$; add the row edge
$(1,m,0)$--$(1,m,1)$ and the vertical edge
$(1,m-e,L-1)$--$(2,m,0)$. The new vertical edge is the $P$-type
upward edge from the even point $s=L-1$ of the predecessor
sector, landing on $(2,m,0)$ with difference $a$; the new row
edge has difference $a$. Sector $m=0$ is the only sector not
patched. When $\alpha$ is even no patch is applied.

\begin{proposition}[Degree and differences]\label{prop-deg}
For every $\alpha$ and every $e$, the skeleton (with patch C
when $\alpha$ is odd) is $2$-regular, and every edge has value
difference $a$ or $b$.
\end{proposition}

\begin{proof}
Count incident selected edges at each point $(r,k,s)$,
attributing each defect point $(r,k,0)$ to the sector $k$ for
which it is $s=0$. Row $0$: the defect point has the
predecessor end edge and the $h$ edge $s=0$, total $2$; $s=1$
has $h$ $s=0$ and $E2_0$, total $2$; $s=2$ has row edge $s=2$
and its $M$ or $P_0$ edge, total $2$; $s\ge3$ has row edges on
both sides (the end edge of $s=L-1$ is counted at the next
defect point), total $2$.

Intermediate rows $1\le r\le\alpha-2$: at $s=1$, a short sector
with $r=1$ has the $M$ edge below and $E2$ above; a short
sector with $r\ge2$ and a long sector in any row have the
$U$ row edge $s=1$ and $E2$ above (the $P_0$ edge lands at
$s=3$); total $2$. At $s=c$ (last point of $U$): the row edge
$s=c-1$ and the edge from below ($E1$ landing when $r\ge2$,
$M$ when short and $r=1$, $P_0$ when long and $r=1$); total
$2$. At $s=c+1$ (first point of $D$): the row edge $s=c+1$
and $E1$ upward; total $2$. At other interior points: row
edges on both sides, total $2$. Defect points $(r,k,0)$ have
the predecessor end edge and the $E2$ (or $E2_0$) landing edge;
total $2$.

Top row $r=\alpha-1$: here $D=\{L-1\}$ and $s=c+1$ coincides
with $s=L-1$. The $s=1$ point has its $U$ row edge (absent
only when $\alpha=2$ and the sector is short, where its two
edges are the $M$ edge and the virtual edge) and one virtual
edge; total $2$. The $s=L-1$ point has the end row edge
$s=L-1$ (counted at the successor defect point) and one
virtual edge (as $B_{k+e}$ above);
the row edge $s=L-2$ is the top-row cut and is not selected;
total $2$. Defect points have the predecessor end edge and the
$E2$ landing edge ($E2_0$ when $\alpha=2$); total $2$. Other
points are as in intermediate rows. Each $p_j$ has its two
virtual edges.

Patch C preserves degrees: it deletes one edge and adds one
edge at each of its four window points
$(1,m,1)$, $(2,m,0)$, $(1,m,0)$, $(1,m-e,L-1)$. The other
skeleton edge at each window point is untouched: at
$(1,m,1)$ it is the $M$ landing edge (short $m$) or the $U_1$
row edge $s=1$ (long $m$); at $(2,m,0)$ the predecessor row-$2$
end edge; at $(1,m,0)$ the $E2_0$ landing edge (patch C does
not delete $E2_0$); at $(1,m-e,L-1)$ the $D_1$ row edge
$s=L-2$. Sector $m=0$ has both candidate edges absent from
the deletion list, and $(1,d-e,L-1)$ occurs as a predecessor
end point only for $m=0$, so sector $0$ keeps its skeleton
degrees. Hence $2$-regularity holds with the patch.

Differences: row edges have difference $a$ or $b$ (pos
neighbours differ by $a$ modulo $S$). $E2$ and $E2_0$ sources
have offset $k+a\ge a$, giving difference $b$. $E1$ sources
have even $s=c+1$ with offset $\ge b$, giving difference $a$,
and land at $s=c+2\le L$ by $c(k,r+1)=c+2$. The $M$ edge has
$s=2$ source with offset $\ge b$ (difference $b$); the $P_0$
edge has difference $a$. Virtual edges have differences $b$
and $a$ by Section 4.2. The patch edges are checked above.
\end{proof}

\subsubsection{\texorpdfstring{Forward excursions: the case $\alpha$ even}{Forward excursions: alpha even}}

Delete the virtual edges. The remaining graph is a disjoint
union of paths; each path end carries one virtual edge. Recall that
$A_j=(\alpha-1,j,1)$ and $B_j=(\alpha-1,j-e,L-1)$ are the two
neighbours of $p_j$, and that $(\alpha-1,m,L-1)=B_{m+e}$. The forward excursion from
$A_j$ follows its non-virtual edge along $U_{\alpha-1}$ toward
increasing $s$, and ends at some $B_{\pi(j)}$, entering
$p_{\pi(j)}$. We show $\pi(j)=j+e$ for all $j$.

Segment endpairings in the skeleton: $U_r(k)$ ($s=1\ldots c$)
has at its $s=1$ end the $E2$ edge upward (or the virtual
edge when $r=\alpha-1$) and at its $s=c$ end the edge from
below ($E1$ landing for $r\ge2$, $M$ or $P_0$ for $r=1$).
$D_r(k)$ ($s=c+1\ldots L-1$) has at its $s=c+1$ end the
$E1$ edge upward (the same edge seen from $U_{r+1}$) and at
its $s=L-1$ end the end row edge to the successor defect
$(r,k+e,0)$, except on the top row where $D=\{L-1\}$ has the
end edge and the virtual edge. Each defect point has the
predecessor end edge and its $E2$ landing edge.

Two-row transfer $T_r$ for $r\ge3$: start at the $U_r$ segment
of sector $k$ and walk toward $s=c$. Then (1) the $E1$ reverse
edge goes to the first point of $D_{r-1}(k)$; (2) along
$D_{r-1}$ to $s=L-1$ and the end edge into the successor
defect $(r-1,k+e,0)$; (3) the $E2$ reverse edge to the first
point of $U_{r-2}(k+e)$. So $T_r$ lowers the row by $2$ and
advances the nominal sector by one step ($+e$), the end edge
being the only nominal change. Its reverse reading $R_r$,
starting from the $D_{r-1}$ end point, goes up by $E1$, back
along $U_r$ to $s=1$, up by $E2$ to $(r+1,k,0)$, and into the
predecessor sector at row $r+1$ by the end edge: rows up by
$2$, nominal sector $-e$, the end edge again the only change.

When $\alpha$ is even, the descent uses
$T_{\alpha-1},T_{\alpha-3},\ldots,T_3$, $(\alpha-2)/2$ pairs
(empty when $\alpha=2$), ending at the $U_1$ end point
$(1,k_0,c(k_0,1))$ in sector $k_0=j+\frac{\alpha-2}{2}e$. The bottom
turn (no patch) reads, for both sector types: from $(1,k_0,c)$
the $M$ or $P_0$ reverse edge to $(0,k_0,2)$, along row-$0$ $D$
to $(0,k_0,L-1)$, the end edge to $(0,k_0+e,0)$, the $h$ edge to
$(0,k_0+e,1)$, $E2_0$ up to $(1,k_0+e,0)$, and the predecessor end
edge back to $(1,k_0,L-1)$. Both ends lie in sector $k_0$: the row-$0$
end edge advances the nominal sector by $e$ and the row-$1$
predecessor end edge retreats by $e$, net $0$. The return uses
$(\alpha-2)/2$ groups $R$, each $-e$, reaching
$(\alpha-1,j,L-1)=B_{j+e}$. The nominal total is
$\frac{\alpha-2}{2}e+0-\frac{\alpha-2}{2}e=0$, and the end
point is $B_{j+e}$, so $\pi(j)=j+e$.

Coverage is now reconciled point by point, not by row lists
alone. The forward excursion segment sequence is: descent
segments (each two-row pair contributes a $U_r$ and a
$D_{r-1}$) $\to$ the three bottom-turn pieces (the row-$0$
$D$ segment, the path through the two defect columns, and
entry into the row-$1$ $D$ segment) $\to$ return segments
(each return group contributes a $D_{r-1}$ and a $U_r$) $\to$
the $B$ endpoint. By rows, the descent meets $U$ segments in
rows $\alpha-1,\alpha-3,\ldots,1$ and $D$ segments in rows
$\alpha-2,\ldots,2$ in successor sectors; the return meets
$D$ segments in rows $1,3,\ldots,\alpha-1$ in predecessor
sectors and $U$ segments in rows $2,4,\ldots,\alpha-2$.
Together each $U_r(k)$ and $D_r(k)$ occurs once, but
the decisive check is at the defect points, where segments
are joined.

For an arbitrary defect point $(r,k,0)$ the two incident
edges are the predecessor end edge
$(r,k-e,L-1)$--$(r,k,0)$ and the $E2$ landing edge
$(r-1,k,1)$--$(r,k,0)$ (with $E2_0$ in place of $E2$ when
$r=1$). The forward excursion traverses this point exactly
once, using each edge once: on the descent, in nominal
sector $k-e$, it reaches the end of $D_{r-1}$, enters
$(r,k,0)$ by the predecessor end edge, and leaves by the
$E2$ reverse to $(r-1,k,1)$, which is steps (2)--(3) of
$T_r$; on the return, it enters $(r,k,0)$ from $(r-1,k,1)$
by the $E2$ edge and leaves by the predecessor end edge to
$(r,k-e,L-1)$, which is steps (2)--(3) of $R_r$. So at every
defect point the two edges are used exactly once each, by
one excursion, and the segment sequence is continuous there
with no omitted or repeated edge. Two defect points need
the same check in the bottom turn, where the pair transfers
do not apply. At $(0,k_0+e,0)$ the bottom turn enters by the
row-$0$ end edge and leaves by $E2_0$; at $(1,k_0+e,0)$ it
enters by $E2_0$ and leaves by the row-$1$ predecessor end
edge to $(1,k_0,L-1)$. The side points in the turn,
$(0,k_0+e,1)$ and $(1,k_0,c)$, likewise have both their edges
used in the turn (the $h$ edge and $E2_0$ at
$(0,k_0+e,1)$; the $U_1$ row edge and the $M$ or $P_0$ edge
below at $(1,k_0,c)$), so the turn uses no edge twice and
omits none of the edges incident to the points it visits.
Each descent pair and bottom turn and return group are
onto disjoint sets of edges covering the segments listed
above, each defect point contributes its two edges exactly
once, and interior segment points contribute their two row
edges. Hence the $d$ excursions partition all non-virtual
edges.
When $\alpha=2$ there are no pairs: from $A_j$ the top-row $U_1$
reaches $(1,j,c)$, its edge from below is $M$ or $P_0$ (not
$E1$), then row-$0$ $D$, the two defect edges, straight to
$(1,j,L-1)=B_{j+e}$; the same conclusion $\pi(j)=j+e$ holds.

Since $\gcd(e,d)=1$, the map $j\mapsto j+e$ on
$\mathbb{Z}_d$ is a single $d$-cycle. The $d$ excursions
joined by virtual edges therefore form one cycle through
every vertex exactly once: a tour at $n^*=\alpha S+d$. The
size $n^*$ is not a multiple of $S$ because $0<d<S$. Hence
$\mu_{\mathrm{Div}}(a,b)\le\alpha S+d$ when $\alpha$ is even.

\subsubsection{\texorpdfstring{Forward excursions: the case $\alpha$ odd, patch C}{Forward excursions: alpha odd, patch C}}

Now $\alpha$ is odd (so $\alpha\ge3$) and patch C is applied.
Patch C changes only the row-$1$ to row-$2$ interface. Row $2$
and above keep the skeleton transfers $T_r$ and $R_r$ with
even-indexed pairs: the descent uses
$T_{\alpha-1},T_{\alpha-3},\ldots,T_4$, $(\alpha-3)/2$ pairs
(empty when $\alpha=3$), ending in sector
$k_0=j+\frac{\alpha-3}{2}e$ at row $2$ (the top row when
$\alpha=3$). The first two steps of $T_2$ ($U_2$ end by $E1$
reverse to $D_1$ first point, along $D_1$ to its end point)
use edges outside the patch window: the $E1$ edge at row $2$
and the $D_1$ segment are both untouched by patch C. For
$\alpha=3$ the same entry is direct: from $A_j=(2,j,1)$ along
the top-row $U_2$ to its $s=c$ end, then the $E1$ edge
(row $1$ to row $2$) reverse to the first point of $D_1$,
then along $D_1$ to $(1,k_0,L-1)$. Note $D_1$ here is the
row-$1$ intermediate segment, while the top-row $D_2=\{L-1\}$
is the $B$ end point; the two are distinct.

After patching, the segment endpairings at the interface are:
$U_1$ in sector $m\ne0$ has its new row edge
$(1,m,0)$--$(1,m,1)$ at the $s=1$ end (its $s=c$ end keeps
$M$ or $P_0$); $D_1$ in sector $k$ with $k+e\ne0$ has the new
$P$ edge $(1,k,L-1)$--$(2,k+e,0)$ at its end (its first point
keeps $E1$); defect points $(1,m,0)$ ($m\ne0$) have the new
row edge and $E2_0$, and $(2,m,0)$ ($m\ne0$) have the new $P$
edge and the predecessor row-$2$ end edge; $(1,0,0)$ and
$(2,0,0)$ keep their skeleton edges. When $\alpha=3$, row $2$
is the top row and the same statements read as top-row defect
points.

\begin{lemma}[Bottom region]\label{lem-bottom}
Let the forward excursion arrive at $(1,k_0,L-1)$, the end
point of $D_1(k_0)$ (having come along the $D_1$ row edge
$s=L-2$). Put $s^*=k_0+e$. The excursion reaches $(2,s^*,0)$
staying in rows $\le2$: by the single new $P$ edge if
$s^*\ne0$, and by the long spiral below if $s^*=0$. When
$\alpha=3$, $(2,s^*,0)$ is a top-row defect point whose other
edge is the predecessor top-row end edge to the $B$ end point.
\end{lemma}

\begin{proof}
Case $s^*\ne0$: patch C is active in sector $s^*$. The point
$(1,k_0,L-1)=(1,s^*-e,L-1)$ has its $D_1$ row edge (the entry)
and, since its end row edge was deleted by patch C in sector
$s^*$, the new $P$ edge to $(2,s^*,0)$. One step reaches the
exit. Nominal change: $+e$ by this edge. Sector $0$ is the
only unpatched sector, so the argument is independent of the
type of $s^*$.

Case $s^*=0$: then $k_0=d-e\pmod d$. The end edge
$(1,k_0,L-1)$--$(1,0,0)$ is retained (sector $0$ unpatched).
The walk reads: end edge into $(1,0,0)$; $E2_0$ reverse to
$(0,0,1)$; $h$ reverse to the defect $(0,0,0)$; predecessor
end edge to $(0,k_0,L-1)$ (nominal $-e$). Then each sector
$k=k_0,k_0-e,\ldots,e$ ($d-1$ sectors) is visited in full:
along $D_0$ reverse to $(0,k,2)$; up by $M$ (short $k$, landing
$(1,k,1)$) or by $P_0$ then $U_1$ reverse (long $k$, landing
$(1,k,1)$); the new $h$ edge to $(1,k,0)$; $E2_0$ reverse to
$(0,k,1)$; $h$ reverse to $(0,k,0)$; predecessor end edge to
the next sector (nominal $-e$). Each visited sector uses its
own edges exactly once: $D_0$, $M$ or $P_0$ and $U_1$, the new
$h$ edge, $E2_0$, $h$, and the predecessor end edge; the
$D_1$ segment of sector $k$ is not used here (it is used by
that sector's own short turn). Finally sector $0$ in full:
$D_0$ reverse to $(0,0,2)$; $M$ up to $(1,0,1)$ (sector $0$ is
short, since $0+e<d$, so $c(0,1)=1$ and there is no $U_1$ walk);
$E2$ up to $(2,0,0)$. Nominal accounting: the entry end edge
counts $+e$ ($k_0\to0$); the partial visit contributes one
$-e$ predecessor jump and each of the $d-1$ middle sectors
one $-e$ jump, $d$ jumps in all; total $+e-de\equiv+e\pmod d$,
exit nominal $0=k_0+e$. Every jump edge used (row-$0$
predecessor end edges, the new $h$ edges, $E2_0$, $M$, $P_0$)
survives patch C: patch C deletes only row-$1$ predecessor end
edges and $E2$ edges at rows $1$--$2$. The walk uses only each
sector's own edges and does not depend on the neighbouring
sector types, so it is valid for every $e\in[1,d-1]$. In
particular for $e=1$ the starting sector $k_0=d-1$ is long and
the remaining middle sectors are short; for $e=d-1$ the
starting sector $k_0=1$ is long (as are the following ones,
$k+(d-1)\ge d$ for $k\ge1$) and there is no short middle
sector; for $d=2$ there is a single middle sector $k_0=1$,
long. The entry point $k_0$ is long in all cases since
$k_0+e=d\ge d$.
\end{proof}

Coverage in rows $0$ and $1$ is reconciled by grouping the
$d$ excursions by $s^*=k_0+e$, which runs over all of
$\mathbb{Z}_d$ as $j$ varies. Rows $\ge2$: $U$ and $D$
segments are used once each by the descent and return
pairs, with the odd-$\alpha$ (even-index) pairs and the
defect-point check of the $\alpha$-even case; there is no
patch effect at rows $\ge2$ except at row-$2$ defect points,
handled below. $D_1$ segments are used by the descent
entry (the first two steps of $T_2$, or the top-row $U_2$
entry when $\alpha=3$), once per sector, since $k_0$ runs
over all sectors.

The remaining edges are assigned as follows. The $d-1$
short turns ($s^*\ne0$) use only their new $P$ edge
$(1,s^*-e,L-1)$--$(2,s^*,0)$ in the bottom region and no
row-$0/1$ segment interior; their other endpoint edges at
$(1,s^*,0)$ and $(1,s^*,1)$ are used by the long spiral,
not by the short turn itself. The single long spiral
($s^*=0$) uses, by the walk in Lemma~\ref{lem-bottom},
exactly the edges listed there for each visited sector:
the partial visit of sector $0$ uses $(1,0,0)$'s two edges,
$(0,0,1)$'s two edges ($E2_0$ and $h$), and $(0,0,0)$'s two
edges ($h$ and the predecessor end edge), once each; each
middle sector $k\ne0$ uses its $D_0$ segment, its $M$ edge
(short $k$) or $P_0$ edge together with its $U_1$ reverse
walk (long $k$), its new $h$ edge, $E2_0$, $h$, and
predecessor end edge, once each, with $(1,k,1)$ contributing
its $M$ landing plus new $h$ edge (short) or its $U_1$ edge
plus new $h$ edge (long), and $(1,k,0)$ contributing its new
$h$ edge plus $E2_0$; the final full visit of sector $0$
uses $D_0$ reverse, $M$, and $E2$ once each. Its $D_1$
segments are not used in the spiral; they are charged to
the descent entry above. Hence every row-$0$ edge ($h$,
$D_0$, $E2_0$, $M/P_0$), every $U_1$ segment, every new $h$
edge, and every row-$1$ defect edge is used exactly once,
by the spiral, except the $P$ edges and $D_1$ segments
charged above.

Defect-point reconciliation completes the count. At
$(0,k,0)$ and $(1,k,0)$ both edges are spiral edges in the
long excursion, used once each in the walk just listed
($(1,k,0)$: new $h$ edge and $E2_0$, after patch C deletes
the predecessor end edge; $(0,k,0)$: $h$ and predecessor
end edge). At $(2,k,0)$ with $k\ne0$ the two edges are the
new $P$ edge, used by the short turn of the excursion with
$s^*=k$, and the predecessor row-$2$ end edge, used as the
return entry of that same excursion: two edges, each once.
At $(2,0,0)$ the two edges are $E2$, used once by the long
spiral as its final step, and the predecessor row-$2$ end
edge, used as the return entry of the $s^*=0$ excursion:
two edges, each once. At $(1,k,1)$ for $k\ne0$ the pair is
as listed in Lemma~\ref{lem-bottom} and lies in the spiral;
at $(1,0,1)$ the pair is $M$ and $E2$, both in the spiral's
final visit. No other defect or interface point has an
unassigned edge, and none is assigned twice. Hence all
non-virtual edges are partitioned by the $d$ excursions.

Nominal total for $\alpha$ odd: descent
$+\frac{\alpha-3}{2}e$; bottom entry $+e$ (the $P$ edge, or
the net $+e$ of the spiral); return
$-\frac{\alpha-3}{2}e$. The end point is
$(\alpha-1,j,L_j-1)$, whose virtual edge joins $p_{j+e}$
(Section 4.2: $p_m$ joins the $s=1$ point of sector $m$ to the
$s=L-1$ point of sector $m-e$, so $(\alpha-1,j,L-1)$ is the
$B$ point for $p_{j+e}$). Thus $\pi(j)=j+e$ also when $\alpha$
is odd. As before, $\gcd(e,d)=1$ makes $\pi$ a single cycle,
the $d$ excursions plus virtual edges form one tour at
$n^*$, and $\mu_{\mathrm{Div}}(a,b)\le\alpha S+d$.

Together with Section 3.3, for $d\ge2$:
$\alpha S<\mu_{\mathrm{Div}}(a,b)\le\alpha S+d$. This proves
Theorem~\ref{thm-main}(iii).

\section{Lean formalization}

The formalized results use Lean~4 with Mathlib \cite{lean,mathlib}
in the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}. All
MuDiv modules listed in this section are in that repository, in
commit \MuDivCommit{}; the MuDiv modules were not public before.
The graph, tour, and $\mu_{\mathrm{Var}}$ definitions are those of
the Conjecture 2 formalization, reused here (\path{Proofs/Leaper_Defs.lean},
\path{Proofs/Leaper_Bridge.lean}, \path{Proofs/Leaper_ListCycle.lean}).
The $\mu_{\mathrm{Div}}$ definition, from
\path{Proofs/MuDiv_Defs.lean}, is:
\begin{Verbatim}[fontsize=\scriptsize]
noncomputable def muDiv (a b : ℕ) : WithTop ℕ :=
  sInf {x : WithTop ℕ | ∃ n : ℕ, x = n ∧ 0 < n ∧ ¬ (a + b) ∣ n ∧
    ∃ E : Finset (Sym2 (Fin n)), IsTour (piGraph a b n) E}
\end{Verbatim}
\path{MuDiv_Defs.lean} also contains the two interface lemmas
\texttt{muDiv\_le\_of\_tour} (a tour at a positive non-multiple
$n$ gives $\mu_{\mathrm{Div}}\le n$) and \texttt{le\_muDiv\_of\_no\_tour}
(no tour below $N$ at positive non-multiples gives $N\le
\mu_{\mathrm{Div}}$), and the $2$-factor bridge feeding the
lower-bound interface. A tour edge set is a Hamiltonian cycle
as in \cite{beluhov}: \texttt{IsTour} requires a closed
Hamiltonian walk in Mathlib's sense, so tours have at least
three edges.

The $d=1$ case is complete. \path{MuDiv_UpperSeg.lean} and
\path{MuDiv_Upper.lean} prove the upper bound
(\texttt{exists\_tour\_top}, \texttt{muDiv\_le\_top}) by the
segment construction of Section 4.1, as an explicit vertex
list with \texttt{isTour\_of\_listCycle}. \path{MuDiv_LowerCount.lean},
\path{MuDiv_LowerCert.lean}, and \path{MuDiv_Lower.lean} prove
the lower bound (\texttt{no\_twoFactor\_below},
\texttt{le\_muDiv\_top}, \texttt{muDiv\_eq\_top}):
$\mu_{\mathrm{Div}}(a,a+1)=a(2a+1)+1$ for $a\ge2$.
\texttt{set\_option maxHeartbeats} occurs at
\texttt{splice\_gap\_eq\_one} in \path{MuDiv_LowerCert.lean}
(1200000) and at \texttt{exists\_tour\_alpha3} in
\path{MuDiv_UpperA3.lean} (1600000); these settings only raise
the elaboration time limit.

For $d\ge2$, the lower bound is complete.
\path{MuDiv_LowerGen.lean} proves \texttt{lt\_muDiv\_gen}:
for coprime $a<b<2a$ with $d\ge2$ (hence $a\ge2$, since
$d\ge2$ and $b<2a$ force $a\ge2$; the source states no
separate $a\ge2$ hypothesis),
$\alpha S<\mu_{\mathrm{Div}}(a,b)$, by the aligned splice of
Section 3.3. The upper bounds for $\alpha=2$ and $\alpha=3$
are complete: \path{MuDiv_UpperA2.lean} proves
\texttt{exists\_tour\_alpha2} and \texttt{muDiv\_le\_alpha2},
and \path{MuDiv_UpperA3.lean} proves \texttt{muDiv\_le\_alpha3}
(from \texttt{exists\_tour\_alpha3}), both by explicit vertex
lists in pos coordinates with \texttt{isTour\_of\_listCycle}.
The general upper bound for $d\ge2$ is complete.
\path{MuDiv_GenSeg.lean} contains the sector coordinates and
segment definitions of Sections 2 and 4.2, and the excursion
blocks as concatenations with \texttt{++} of the down pairs,
the bottom turn, and the return groups. Concatenating in this
way repeats each shared endpoint. The even and odd layers
therefore use de-duplicated variants: \path{MuDiv_GenEven.lean}
proves \texttt{exists\_tour\_gen\_even} for $\alpha$ even, with
the excursion block \texttt{excursionEvenT} dropping the first
point of each return segment, and the odd layers below use
drop-head blocks. In \path{MuDiv_GenSeg.lean} the composite
definitions \texttt{upGroup}, \texttt{spiralSector},
\texttt{spiralSector0}, \texttt{bottomOdd}, \texttt{excursionEven},
and \texttt{excursionOdd} are used only inside that file;
outside it they occur only in comments. For $\alpha$ odd,
\path{MuDiv_GenOddA.lean} defines the drop-head blocks
\texttt{downPairO}, \texttt{upGroupO}, \texttt{spiralSectorO},
\texttt{spiralSector0O}, \texttt{bottomOddO}, and
\texttt{excursionO}, and the seam lemmas for the excursion;
\path{MuDiv_GenOddS.lean} proves the coverage of the long
spiral and the excursion routing. Both files carry a
file-level \texttt{set\_option maxHeartbeats 800000}.
\path{MuDiv_GenOdd.lean} proves \texttt{exists\_tour\_gen\_odd}
for $\alpha$ odd. \path{MuDiv_Gen.lean} splits on the parity of
$b/(b-a)$ and proves \texttt{exists\_tour\_gen} and
\texttt{muDiv\_le\_gen}
($\mu_{\mathrm{Div}}(a,b)\le\alpha S+d$); the target size
$\alpha S+d$ is not divisible by $a+b$, since $a+b$ dividing
$\alpha S+d$ would force $a+b$ to divide the remainder $d$,
and $0<d<a+b$. In each case the tour is an explicit vertex
list (\texttt{isTour\_of\_listCycle}): in the order of
Section~4.2, excursion blocks $E_0,p_e,E_e,p_{2e},\ldots$
built from the up and down segments of the sectors, the
bottom turn, and the return segments, with the seam points
written out explicitly.

Axiom checks are recorded in \path{Proofs/Check/MuDivUpper.lean}
and \path{Proofs/Check/MuDivEq.lean} for the $d=1$ case, in
\path{Proofs/Check/MuDivGen.lean} for the $d\ge2$ lower bound
and the $\alpha=2$ upper bound, in
\path{Proofs/Check/MuDivGen2.lean} for the $\alpha=3$ upper
bound, and in \path{Proofs/Check/MuDivGen3.lean} for the
general upper bound. Each check prints \LeaperAxioms{} for its
theorems; for \texttt{exists\_tour\_gen} and
\texttt{muDiv\_le\_gen} the printed list is
\LeaperAxioms{}. The $d=1$, $\alpha=2,3$, and general checks
were run against the modules listed above. No \path{sorry},
\path{admit}, custom axiom, or \texttt{native\_decide} occurs
in these modules, apart from the four \texttt{maxHeartbeats}
settings listed above.

\begin{remark}[Scope]
Theorem~\ref{thm-main}(i) and Theorem~\ref{thm-main}(iii) are
formalized in full, including the general upper bound for
$d\ge2$. Theorem~\ref{thm-main}(ii) is Lemma 4 of
\cite{beluhov}, recalled in Section 1 and not formalized.
All MuDiv modules, including \path{MuDiv_Defs.lean}, are in
the public repository in commit \MuDivCommit{}; the MuDiv
modules were not public before. The reused Leaper modules are
also public, from the Conjecture 2 formalization. No statement
in Sections 3 and 4 depends on the Lean status.
\end{remark}

\section{Computational checks}

This section is a computational remark, not part of the proof.
Each run below is a self-written implementation of the
construction or certificate stated in this note, checked under
a 1 GB memory cap in a single process. The case counts below are taken directly from the saved run logs.

For the $d=1$ upper bound (Section 4.1), the segment formulas
were implemented literally and checked for $a=2,\ldots,60$:
every vertex exactly once, every cyclic consecutive difference
in $\{a,a+1\}$, and the stated first-vertex and last-vertex formulas. All $a$
passed (log ends with \texttt{FAILS: []}, \texttt{DONE}).

For the $d=1$ lower bound (Section 3.2), the certificate was
evaluated directly for $a=2,\ldots,20$, all non-multiples
$n\le a(2a+1)$: 5738 cases, minimum gap $2g=2$, with every
intermediate closed form of Section 3.2 asserted against the
direct count (log ends \texttt{DONE}).

For the $d\ge2$ lower bound (Section 3.3), the certificate was
implemented from its definition and checked for all coprime
$(a,b)$ with $a\le25$ and $d\ge2$, at all non-multiples
$n<\alpha S$: 23835 cases, minimum $g$ equal to $1$, with the
six class formulas and the regime branch values asserted
(log ends \texttt{DONE}).

For the $d\ge2$ upper bound (Section 4.2), the unified
construction (skeleton, plus patch C when $\alpha$ is odd)
was implemented in value coordinates independently of the
proof text and checked for all coprime pairs with $a\le150$
and $d\ge2$: 6708 pairs. Checks per pair: no repeated edge,
every edge difference in $\{a,b\}$, every vertex degree $2$,
a single cycle of length $n^*$ from vertex $0$, the forward
transfer $\pi(j)=j+e$, the offset table of Section 4.2 at
every point, and, for odd $\alpha$, the bottom-region claim
of Lemma~\ref{lem-bottom} per excursion. All 6708 pairs
passed (log ends \texttt{DONE}), split as 4680 with $\alpha$
even, 439 with $\alpha$ odd and $e\in\{1,d-1\}$, and 1589 with
$\alpha$ odd and $2\le e\le d-2$. An independent second
implementation of the odd-$\alpha$ construction (patch C)
checked the same odd-$\alpha$ pairs ($a\le150$) for a single
Hamiltonian cycle, with agreeing counts.

These ranges were traced to the constructions above and
spot-checked by hand at small parameters (for example the
$d=1$ sequences at $a=2$ and $a=3$); they were not all
recomputed for this note. The 107 pairs mentioned in
Section 1 are quoted from \cite{beluhov}, not recomputed
here. No claim in Sections 3 and 4 rests on these runs.

\section*{Acknowledgments}

This note and the accompanying Lean formalization were
produced with the assistance of Claude (Anthropic), an AI
system, for both the formalization and the writing, under the
author's direction. The author is Yufeng Liu (Hokkaido
University, ORCID \texttt{0009-0006-8032-7848}).

\end{document}